\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,microtype}
\usepackage[colorlinks=true,allcolors=black,pdfauthor={PeiFeng Zeng},pdftitle={Two-level sieving and weight-preserving reduction for odd distinct coverings}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\pos}[1]{\left(#1\right)_{+}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\bound}{2\cdot 10^{15}}
\newcommand{\den}{5\,000\,000}
\newcommand{\M}{\mathcal M}
\newcommand{\F}{\mathcal F}
\newcommand{\U}{\mathcal U}
\newcommand{\mass}{\mathcal S}
\newcommand{\wt}{\Omega}
\newcommand{\rk}{\omega}
\title{Two-level sieving and weight-preserving reduction\\for odd distinct coverings}
\author{PeiFeng Zeng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $Q$ be the least common multiple of finitely many distinct odd
moduli greater than one, with one residue class per modulus. Remove
the full powers of its seven smallest prime factors, or all if fewer,
leaving $q$. If the divisors of $q$ greater than one have reciprocal
sum at most $1/28$, the uncovered density exceeds $1/70000$, regardless
of the exponents in $Q$. In particular this holds when $Q$ has nine
distinct prime factors and the eighth smallest is at least $59$.
We also give a two-level sieve proving uncovered density greater than
$1/\den$ when the product obtained by replacing the prime factors of
$Q$, in order and with exponents unchanged, by the smallest odd primes
is at most $\bound$. Finally we replace a hypothetical cover by one
with the same total exponent sum and explicit bounds on individual
exponents. The number of primes can increase. We formalize these
partial results in Lean; they do not decide the Erd\H{o}s--Selfridge problem.
\end{abstract}

\section{Result and reduction to finitely many profiles}

Let $\F=\{\xi_d\bmod d:d\in\M\}$, where $\M$ is a nonempty finite set
of odd integers greater than one. Write $Q=\operatorname{lcm}(\M)$ and
let $\rho(\F)$ be the fraction of residues modulo $Q$ outside every
class of $\F$. For $Q=\prod_{i=1}^n P_i^{e_i}$ with $P_1<\cdots<P_n$,
put $Q_* = \prod_{i=1}^n p_i^{e_i}$, where $p_i$ is the $i$th odd
prime. In particular, $Q_*\leq Q$. The exponents are not reordered.

\begin{theorem}\label{thm:main}
If $Q_*\leq\bound$, then $\rho(\F)>1/\den$. In particular, any
covering of the integers with distinct odd moduli greater than one
has $Q\geq Q_*>\bound$.
\end{theorem}

Write $\mass(d)=\sum_{a\mid d}1/a$ and $q=\prod_{i>7}P_i^{e_i}$,
with an empty product equal to one. Put $\rk(Q)=n$ and $\wt(Q)=\sum_i e_i$.

\begin{theorem}\label{thm:tail}
If $\mass(q)-1\le 1/28$, then $\rho(\F)>1/70000$. In particular, a cover
requires $\mass(q)-1>1/28$. There is no bound on any $e_i$.
\end{theorem}

Call a positive odd integer $N$ \emph{coverable} if one can cover all residues
modulo $N$ by choosing one class for each divisor $d>1$ of $N$.
This is equivalent to allowing any subset of these divisors, by completion.

\begin{theorem}\label{thm:weight}
If $\F$ covers, there is a coverable $N=\prod_{i=1}^K p_i^{b_i}$ such that
\[
 \max\{9,\rk(Q)\}\le K\le\wt(Q),\qquad
 \sum_{i=1}^K b_i=\wt(Q),\qquad
 1\le b_i\le\left\lfloor\frac{p_{K+1}-1}{p_i}\right\rfloor .
\]
\end{theorem}

\subsection{Context}
The Erd\H{o}s--Selfridge problem asks whether such a covering exists
\cite{ep}. The MathLab preprint \cite{ml} gives $Q>10^{15}$ for a cover
and $\rho\geq 1/23300$ for $Q<168131152814625$. Our density estimate
is weaker on that smaller interval but applies over a larger range.
A public computational draft by IEadCa1~\cite{iead} reports the stronger
exclusion $Q>10^{18}$, also using prime compression. Its weighted
estimates are relevant to density as well: a surviving mass $s$ with
density relative to uniform measure bounded by $C$ implies $\rho\ge s/C$.
We have not verified that full computation and claim neither a record
period bound nor priority for the density bound in Theorem~\ref{thm:main}.
Here we count surviving residues directly and formalize the result.

Mian and Siddique \cite{ms} formalized the exclusion through $10000$.
Schroeder \cite{sch} proves $\rk(Q)\ge9$ for a cover, without any change of
period. Theorem~\ref{thm:weight} does not give that rank theorem: the
integer $K$ refers to a replacement. Our proof uses no prior rank bound.
For other restrictions, Dai et al.~\cite{dai} obtain $45\mid Q$ and a
minimum modulus at most $9$; see also the rank-dependent divisibility
conditions studied by Wang~\cite{wang} and the prime-power analysis of
Eriksson~\cite{eriksson}.

The method belongs to the distortion approach of Balister et al.~\cite{bbmst}.
Schroeder \cite{sch} retains the joint geometry of the first two prime
coordinates. For averaging in the digit reduction see
\cite[Appendix~C.1]{sch}; see also \cite{ml}. We use the
shared ternary choices of \cite[Section~3]{ml}. In the final
case of \cite[Section~5]{ml}, the quinary measure is conditioned using
the class modulo $15$. Here we count leaves instead of assigning
conditional densities. Removing two full families of mixed moduli at
the outset gives a bound on how many positions any later ternary
condition can occupy. Hackmon~\cite[Section~3.2]{hackmon} also singles out the
families $3\cdot5^j$ and $9\cdot5^j$ in studying restrictions on the
number and size of the moduli. No previously computed exclusion is an input.
Sections~2--5 prove Theorem~\ref{thm:main}. Section~\ref{sec:trim} modifies
the sieve to prove Theorem~\ref{thm:tail} and exclude one specified period.
Section~\ref{sec:spread} uses this exclusion in Theorem~\ref{thm:weight}.

\subsection{Transferring an uncovered fraction}
In the Chinese remainder representation, a residue in coordinate $i$
is a string of $e_i$ base-$P_i$ digits starting with the units digit.
A congruence with exponent $s$ in that coordinate prescribes its first
$s$ digits. We call this a depth-$s$ condition, including the unrestricted
condition at depth zero.

\begin{lemma}\label{lem:transfer}
Let $N=\prod_{i=1}^n p_i^{f_i}$ with $f_i\ge e_i$. Suppose every
family with one class for each divisor $d>1$ of $N$ leaves at least
$G$ residues modulo $N$ uncovered. Then $\rho(\F)\ge G/N$.
\end{lemma}
\begin{proof}
Map the $N$-box to the $Q$-box by keeping only the first $e_i$ digits
in coordinate $i$ and reading their values in base $P_i$. This is
possible since $p_i\le P_i$. Denote the resulting map by $f$. For any
$z\in\Z/Q\Z$, pull the family back by $x\mapsto f(x)+z$. Subtracting
$z$ from each prescribed residue before reading its digits shows that
each preimage is empty or a single class with the original exponent
vector. The nonempty preimages thus have distinct moduli. Completing
the missing divisors arbitrarily can only decrease the uncovered count.
Writing $\U$ for the uncovered residues modulo $Q$, we get
\[
 G\le \frac1Q\sum_{z\bmod Q}\sum_{x\bmod N}\ind_{\U}(f(x)+z)
   =N\rho(\F).
\]
No uniformity or injectivity of $f$ is needed. The same proof allows any
distinct replacement primes no larger than their originals, and extra
coordinates on the source side: just ignore the extra coordinates in $f$.
\end{proof}

Put $B=\bound$ and $D=\den$. Since $Q_*$ is odd, $Q_*\le B$ implies
$Q_*<B$. Increase the exponent of $3$ as long as the product stays
below $B$. By Lemma~\ref{lem:transfer} it suffices to check the profiles
\begin{equation}\label{eq:profiles}
 N=\prod_{i=1}^n p_i^{e_i},\qquad e_i\ge1,\qquad B/3\le N<B,
\end{equation}
where the $e_i$ now denote the enlarged exponents. For each such
profile we require a lower bound $G$ with $DG>N$. Through Section~5 the
family has exactly one class for each nontrivial divisor of $N$.

\section{A sieve with constant branching numbers}
For coordinate $i$ define
\begin{equation}\label{eq:parameters}
 q_i=p_i^{e_i},\qquad a_i=\sum_{d=1}^{e_i}q_i/p_i^d,
 \qquad u_i=q_i-a_i,\qquad v_i=u_i-t_i a_i.
\end{equation}
Here $t_i$ is a nonnegative integer chosen so that $v_i\ge q_i/p_i$.
First remove the classes of moduli $p_i^d$. Their union has size at most
$a_i$ in this coordinate, so we may keep exactly $u_i$ values avoiding
all of them. Call all remaining classes mixed.

\subsection{The cost of a step}
Assign each mixed class to the largest prime dividing its modulus.
At stage $i$, let $X$ be the retained prefixes before coordinate $i$.
For $x\in X$ and $1\le d\le e_i$, let $F_d(x)$ count stage-$i$
classes with new exponent $d$ whose earlier conditions hold at $x$.
No more than $\sum_d(q_i/p_i^d)F_d(x)$ of the $u_i$ children are hit.
Keep $v_i$ distinct children, preferring those not hit at this stage.
If $b_x$ children are hit, we discard $\min(b_x,t_i a_i)$ of them.
Thus, writing $z_+=\max(z,0)$, the number of retained children hit at
$x$ is at most
\begin{equation}\label{eq:excess}
 \pos{\sum_d(q_i/p_i^d)F_d(x)-t_i a_i}
 \le \sum_d(q_i/p_i^d)\pos{F_d(x)-t_i}.
\end{equation}
Even prefixes hit at an earlier stage are extended. Consequently a
bound $L_i$ on the sum of \eqref{eq:excess} over $X$ costs at most
$L_i\prod_{j>i}v_j$ final leaves. Equivalently, if $G_{i-1}$ is a
lower bound on the number avoiding all earlier classes, then
\begin{equation}\label{eq:rec}
 G_i=v_iG_{i-1}-L_i
\end{equation}
is a lower bound after this step. The charge is over \emph{all}
prefixes, not just the surviving ones.

\subsection{Compression on an adaptive tree}
The chosen children of a prefix can depend on the prefix. The following
argument uses their number, not their identities. For a finite set $X$,
\begin{equation}\label{eq:variational}
 \sum_{x\in X}\pos{F(x)-t}=
 \max_{A\subseteq X}\left(\sum_{x\in A}F(x)-t\card{A}\right).
\end{equation}
Indeed one may take $A=\{x:F(x)>t\}$.

\begin{lemma}[Reverse compression]\label{lem:reverse}
Suppose that after an arbitrary initial set of roots, every prefix has
exactly $v_j$ children at step $j$, labelled by distinct coordinate
values. Let $F$ be the sum of indicators of conditions, each specifying
a set of roots and one digit prefix per later coordinate, possibly
empty in length. In \eqref{eq:variational} one may upper bound the sum
by replacing the tree above every root by a product of index sets
$\{1,\ldots,v_j\}$. A positive depth $s$ at $j$ is replaced by
$z_j\le q_j/p_j^s$ and depth zero by all indices. The root conditions
do not change.
\end{lemma}
\begin{proof}
Fix $A$. At the last step, over each parent replace its part of $A$ by
the initial segment of the same size. A condition satisfied up to that
parent meets the old part in at most the smaller of its size and the
stated cap. The new intersection has this size. A condition failing
earlier still contributes zero. Thus every intersection with $A$ can
only increase and the penalty $t\card A$ stays fixed. For each fixed
last index the new last condition is independent of the parent. With
any compressed suffix fixed, each condition on the remaining tree is
therefore its original prefix condition or the empty set. The same
operation applies at the preceding step. Continuing backwards
proves the claim and taking the maximum proves the bound. The same
one-step argument works with a different fibre size at each root when
we stop immediately after compressing that fibre.
\end{proof}

At a compressed coordinate put
\[
 K_j(z)=1+\sum_{s=1}^{e_j}\ind_{\{z\le q_j/p_j^s\}},\qquad
 1\le z\le v_j.
\]
Its multiplicity histogram is given by consecutive differences of
$(v_j,q_j/p_j,\ldots,1,0)$, starting at multiplicity one. For the
ordinary test start with one empty prefix and $G_0=1$. Write $H_i(k)$
for the number of index tuples before stage $i$ with $\prod_{j<i}K_j=k$.
Initialize $H_1(1)=1$ and all other entries to zero. A value $l$ of
$K_i$ with frequency $c$ adds $cH_i(k)$ to $H_{i+1}(kl)$.

\begin{proposition}\label{prop:ordinary}
In the ordinary test a valid charge in \eqref{eq:rec} is
\begin{equation}\label{eq:ordinary}
 L_i=a_i\sum_k H_i(k)\pos{k-1-t_i}.
\end{equation}
\end{proposition}
\begin{proof}
For each new depth $d$, Lemma~\ref{lem:reverse} bounds the excess using
the compressed count. It is $k-1$: every earlier exponent vector
compatible with the indices occurs once, except the zero vector, which
would give a pure power. Sum \eqref{eq:excess} over the new depths.
\end{proof}

\section{Two levels of mixed classes}
The ordinary test permits each earlier digit condition to fill its
entire cap independently of the other conditions. In particular it
forgets that removing a class modulo $15$ or $45$ restricts where a
later class can meet the surviving rows. We retain this information
for the first two ternary depths, then resume the sieve at $p_3=7$.

\subsection{Building the initial set}
Suppose $n\ge2$, $h=e_1\ge2$ and $e=e_2\ge1$. Use the notation
\[
 a=a_1,\quad b=a_2,\quad u=u_1,\quad v=u_2,\quad
 R=3^{h-1},\quad L=3^{h-2},\quad W=5^{e-1}.
\]
After the pure-power deletions take $u$ ternary rows and $v$ quinary
positions per row. The row set lies in the two residue classes modulo
$3$ not excluded by the pure class modulo $3$. Call these branches
left and right. Each has at most $R$ rows and at least
$u-R=(R+1)/2\ge L$ rows.

Consider the classes of moduli $3^s5^j$ for $s=1,2$ and $1\le j\le e$.
For $s=1$ mark all rows of the branch prescribed by the class. For
$s=2$ mark a set of exactly $L$ rows in its branch containing all
retained rows satisfying the ternary condition. This is possible since
a depth-two condition uses at most $L$ rows. A class in the already
excluded branch can be assigned to either remaining branch and marked
by the same rule, since it hits no retained points. Name the branch
marked by the class modulo $15$ the left one.

Each mark of index $j$ costs $5^{e-j}$ positions in its row. In a row
with total cost $c$, remove exactly $c$ positions, including every
point actually hit by the classes under consideration. Indeed the
union has size at most $c$, and
\begin{equation}\label{eq:slack}
 c\le 2b\le v-W,\qquad v-W-2b=(W+3)/4.
\end{equation}
These extra deletions are made only to choose a subset of the original
box; they need not be realizable by congruence classes.

Let $r\in\Z$ count the left rows, and let $I,J$ be the sums of
$5^{e-j}$ for the classes assigned left at depths one and two,
respectively, counting each class once. All possibilities lie in
\begin{equation}\label{eq:triples}
 u-R\le r\le R,\qquad I,J\in S_e:=
 \left\{\sum_{d=0}^{e-1}\epsilon_d5^d:\epsilon_d\in\{0,1\}\right\},
 \qquad I\ge W.
\end{equation}
The last inequality records the class modulo $15$. The right budgets
are $b-I,b-J$. If $X_2$ denotes the resulting set of pairs, then
\begin{equation}\label{eq:initial}
 \card{X_2}=uv-rI-(u-r)(b-I)-Lb,\qquad
 G_2=\card{X_2}-(a-R-L)b.
\end{equation}
Indeed each depth-two class is charged on $L$ rows. The last term
in $G_2$ bounds, by summing full sizes, all classes of moduli $3^s5^j$
with $s\ge3$, $j\ge1$. These are charged but their points are not
removed from $X_2$. This distinction lets every point of $X_2$ serve
as a root for exactly the same number of later extensions.

\subsection{The layer caps}
For a later stage $i\ge3$ and new depth $d$, first apply
Lemma~\ref{lem:reverse} above the roots $X_2$ to coordinates
$i-1,\ldots,3$. With their indices fixed, compress the quinary fibre
of each row, keeping the rows separate. At quinary index $z$ the
number of allowed quinary exponents, including zero, is
\[
 1+\sum_{l=1}^{e}\ind_{\{z\le5^{e-l}\}}.
\]
Call the indices giving value $j$ layer $j$. With no marks the widths
$w_1,\ldots,w_{e+1}$ are the consecutive differences of
$(v,W,5^{e-2},\ldots,1,0)$, meaning $(v,1,0)$ if $e=1$.
By \eqref{eq:slack} only layer one loses width, precisely $c$ in a
row of cost $c$. The layers refer to compressed indices, not to the
original quinary digits.

\begin{lemma}[Branch caps]\label{lem:cap}
Use $(M,A,E)=(r,I,J)$ on the left and $(u-r,b-I,b-J)$ on the right.
Put $x_s=\min(M,3^{h-s})$ for $0\le s\le h$. For fixed tail indices,
a depth-$s$ ternary condition in that branch meets at most
\begin{equation}\label{eq:cap}
 C_{s,j}(M,A,E)=
 \begin{cases}
 x_s(w_1-A)-\pos{x_s+L-M}E,&j=1,\\
 x_s w_j,&2\le j\le e+1
 \end{cases}
\end{equation}
positions of layer $j$. At $s=0$ the formula gives the exact layer
size in the branch. The caps are nonincreasing in $s$.
\end{lemma}
\begin{proof}
The condition involves at most $x_s$ rows. Enlarge to that many if
necessary. Every such row pays $A$ in the first layer. Each depth-two
mark covers $L$ of the $M$ rows, hence meets at least
$(x_s+L-M)_+$ of the enlarged set. Sum the losses over the marks;
they are additive by construction even if the original classes
overlapped. For all $M$ rows these intersection counts are exact.
The first expression is nondecreasing in $x_s$ since
$w_1-A-E\ge0$ by \eqref{eq:slack}. The other layers have constant row
widths.
\end{proof}

\section{Sharing branch choices across layers}
At stage $i\ge3$ let $H_i(k)$ now count the tuples of indices in
coordinates $3,\ldots,i-1$ with product of multiplicities $k$.
Thus $H_3(1)=1$ and the same histogram update as before applies.
Fix a tail tuple, a layer $j$, and a new depth $d$. Write $m=jk$,
$t=t_i$ and $C_s^L,C_s^R$ for the two lists in \eqref{eq:cap} at this
layer. There are $m-1$ compatible exponent vectors at ternary depth
zero, the omitted vector giving the pure power $p_i^d$. At each
positive ternary depth $s$ there are $m$ vectors before checking the
ternary condition. Exactly one of them corresponds to the modulus
$3^s p_i^d$. It has no quinary or intermediate condition, so its
branch is fixed across \emph{all} layers and tail tuples for this
$(i,d)$. Call this choice the anchor $\alpha_s\in\{L,R\}$. If its
rows are absent, either choice gives an upper bound.

\subsection{An upper bound by subset sizes}
For $0\le x\le C_0^L$ and $0\le y\le C_0^R$ put
\[
 b_s^L=\min(x,C_s^L),\qquad b_s^R=\min(y,C_s^R),\qquad
 b_s^*=\max(b_s^L,b_s^R).
\]
Define, for $\alpha=(\alpha_1,\ldots,\alpha_h)$,
\begin{align}
 U_{j,k,t}(\alpha)&=\max_{x,y}\left\{
 (m-1-t)(x+y)+\sum_{s=1}^h\big[(m-1)b_s^*+b_s^{\alpha_s}\big]
 \right\},\label{eq:anchor}\\
 V_{j,k,t}&=\max_{x,y}\left\{
 (m-1-t)(x+y)+m\sum_{s=1}^h b_s^*\right\}.
 \label{eq:free}
\end{align}
The maxima are over integer sizes. Use $T_{j,k,t}(\alpha)=U_{j,k,t}(\alpha)$
when $m\le t$, and $T_{j,k,t}(\alpha)=V_{j,k,t}$ otherwise. Replacing
$U$ by $V$ relaxes a constraint and cannot lower an upper bound.

\begin{proposition}\label{prop:branch}
For a configuration giving the triple $(r,I,J)$, start at
\eqref{eq:initial}. A valid charge in \eqref{eq:rec} is
\begin{equation}\label{eq:charge}
 L_i=a_i\max_{\alpha\in\{L,R\}^h}
 \sum_{k}H_i(k)\sum_{j=1}^{e+1}T_{j,k,t_i}(\alpha).
\end{equation}
One may replace all terms by $V_{j,k,t_i}$ for a less costly test.
\end{proposition}
\begin{proof}
Fix $d$ and a test set in \eqref{eq:variational} after the compressions
above. Let $x,y$ count its points in the two parts of the current
layer for one tail tuple. The depth-zero terms and the penalty give
$(m-1-t)(x+y)$. By Lemma~\ref{lem:cap}, a positive-depth term meets
at most $b_s^L$ or $b_s^R$ test points, according to its branch. Give
each non-anchor term the better choice. The anchor still has its
actual branch, so \eqref{eq:anchor} bounds the contribution. This
relaxation does not require the maximizing sizes or the non-anchor
choices to be simultaneously realizable.

For this $d$ the same $\alpha$ works throughout. Sum over all states
before maximizing over $\alpha$. Another $d$ may use another vector,
but the same numerical maximum bounds each such sum. The weights in
\eqref{eq:excess} add to $a_i$, proving \eqref{eq:charge}.
\end{proof}

\subsection{Two ways of computing the maxima}
\label{sec:max}
For the subset calculation, it suffices to try
\begin{equation}\label{eq:grid}
 x\in\{0,C_0^L,\ldots,C_h^L\},\qquad
 y\in\{0,C_0^R,\ldots,C_h^R\}.
\end{equation}
Indeed, since $m-1,m\ge0$, we can fix a side for each $b_s^*$ and
maximize over those choices and $x,y$ in either order. For each
assignment the expression is
affine on each rectangle of the grid, hence maximized at a vertex.
All vertices are integral. This argument does not impose any restriction
on the triples in \eqref{eq:triples}.

For the allocation calculation set $f(z)=(m-1-t+z)_+$. For a fixed
assignment of the maxima let $d_s$ be the amount sent left at depth $s$.
In \eqref{eq:anchor} it is
$\ind_{\{\alpha_s=L\}}+(m-1)\epsilon_s$, where $\epsilon_s\in\{0,1\}$;
in \eqref{eq:free} it is $m\epsilon_s$. Write $P_s=\sum_{l\le s}d_l$,
$P_0=0$. The left contribution, maximized over $x$, is
\begin{equation}\label{eq:tel}
 C_0^L f(0)+\sum_{s=1}^h C_s^L\big[f(P_s)-f(P_{s-1})\big].
\end{equation}
To see this, the gain from increasing $x$ from $z-1$ to $z$ is
$m-1-t+\sum_{s:C_s^L\ge z}d_s$. These gains are nonincreasing, so
the optimum sums their positive parts. The caps decrease with depth;
telescoping those positive parts gives \eqref{eq:tel}. For the right
contribution replace $C_s^L$ by $C_s^R$ and $P_s$ by $sm-P_s$.

After $s$ depths, $P_s$ is determined by the fixed anchors and the
number of ones among $\epsilon_1,\ldots,\epsilon_s$. For each such
count retain the largest accumulated sum of the two expressions,
trying both next bits. This gives the allocation dynamic program.
For $m>t$ the unrestricted formula further simplifies to
\[
 V_{j,k,t}=(m-1-t)(C_0^L+C_0^R)+m\sum_{s=1}^h\max(C_s^L,C_s^R),
\]
since taking both full sizes maximizes every term.

\section{Finite verification}
\label{sec:verification}
The product of the first thirteen odd primes is $6541380665835015>B$.
For each $1\le n\le12$, generate profiles in \eqref{eq:profiles} by
increasing each new exponent from one until the partial product times
the remaining required primes is at least $B$. At the last coordinate
keep just the products $N$ with $3N\ge B$. The pruning uses only lower
bounds on the remaining factors. In particular there is no restriction
that successive exponents decrease.

Use the first $n$ entries of the following threshold list:
\begin{equation}\label{eq:thresholds}
 (0,0,1,3,5,7,7,11,15,15,19,23).
\end{equation}
For $N_0=1421472473796375$ only, use
$(0,0,1,3,4,5,8,11,15,16)$ in the two-level test. These are fixed
inputs, not results of an optimization that needs to be reproduced.
Both calculations check $v_i\ge q_i/p_i$ at all regular steps.

\begin{proposition}[Finite calculation]\label{prop:finite}
For every profile in \eqref{eq:profiles}, either the ordinary test gives
$DG_n>N$, or $n\ge2$, $e_1\ge2$ and the two-level test gives
$DG_n>N$ for every triple in \eqref{eq:triples}.
\end{proposition}
\begin{proof}[Computer-assisted verification]
The following algorithm specifies the complete test. For a list of
steps starting at $i_0$, begin the histogram at the single entry
$H_{i_0}(1)=1$. At each step apply \eqref{eq:rec} and then multiply
the histogram by the local multiplicities as in Section~2. Restart
the histogram and the lower bound whenever a test is repeated.

\begin{enumerate}
\item On the current profile take $G_0=1$ and apply
\eqref{eq:ordinary} at $i=1,\ldots,n$. If $DG_n>N$, accept the profile.
\item Otherwise check $n\ge2$ and $e_1\ge2$. Loop over every integer
$r$ and both subset sums $I,J$ in \eqref{eq:triples}. For each triple
compute \eqref{eq:initial} and \eqref{eq:cap}.
\item Starting at $G_2$, apply \eqref{eq:charge} for $i=3,\ldots,n$,
first using only $V$. If $DG_n\le N$, repeat with $T$ and the maximum
over the $2^h$ anchor vectors at each step. Reject if $DG_n\le N$
still holds. Accept the profile only when every triple passes.
\end{enumerate}
Since $U\le V$, any triple passing the first test in step 3 would
also pass the refinement.

The counts by number of primes are as follows.
\begin{center}\small
\setlength{\tabcolsep}{4.3pt}
\begin{tabular}{lrrrrrrrrrrrr}
\toprule
$n$&1&2&3&4&5&6&7&8&9&10&11&12\\
\midrule
Profiles&1&21&166&671&1704&2769&3136&2378&1148&364&64&5\\
Two-level&0&0&0&0&0&0&0&6&13&5&0&0\\
\bottomrule
\end{tabular}
\end{center}
Of the $12427$ profiles, $12403$ pass at the first step. The remaining
$24$ require a total of $80520$ triples: a profile has
$(2R-u+1)2^{2e-1}$ triples since the leading digit of $I$ must be one.
Exactly $105$ triples require the anchor refinement. None fails.
The smallest returned ratio over the accepted tests is
\begin{equation}\label{eq:minimum}
 \frac{298881378}{1421472473796375}>\frac{1}{\den}.
\end{equation}
The numerator times $D$ exceeds the denominator by $72934416203625$.
This is a minimum of computed bounds, not a claim of sharpness.

The companion programs \texttt{verify.py} and \texttt{dual.py} use
the two evaluations in Section~\ref{sec:max}. The first enumerates
profiles by rank and scales each stage charge by the later branching
numbers. The second generates all ranks in one traversal, uses the
subset grid \eqref{eq:grid}, and updates the running bound by
\eqref{eq:rec}. Both use only integer arithmetic for decisions. Running
\texttt{python -B compare.py} with Python 3.13 compares the complete
traces. The two lists of profiles, all $12427$ ordinary scores, the
$80520$ unrestricted scores, and all $105$ refined scores agree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For a completed family on a profile, Proposition~\ref{prop:ordinary}
or Proposition~\ref{prop:branch} gives a valid lower bound for the
uncovered count. In the second case take the minimum across triples;
the construction of $X_2$ ensures the actual choice is included.
Proposition~\ref{prop:finite} and Lemma~\ref{lem:transfer} now give
the strict density bound. A cover has zero uncovered density.
\end{proof}

\subsection{The limiting calculation}
For $N_0$ the exponents are $(5,3,2,1,1,1,1,1,1,1)$ and a minimizing
triple is $(r,I,J)=(81,31,31)$. Here $u=122$, $v=94$, $L=27$ and
$b=31$. The four quinary widths before row deletions are $69,20,4,1$.
In the first layer the left and right caps, starting at depth zero, are
\[
 (2241,2241,1026,342,114,38),\qquad (2829,2829,1863,621,207,69).
\]
The initial set has $8120$ points and $G_2=8120-13\cdot31=7717$.
For this triple, using only $V$ returns $-99551665398$. The following
table gives both stage charges and the running lower bound using $T$.
The final step, for example, is $14\cdot14811697522-207064883930$.
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
$p_i$&$t_i$&$v_i$&$L_i$ using $V$&$L_i$ using $T$&$G_i$ using $T$\\
\midrule
7  &1 &33&82144&82144&172517\\
11 &3 &7 &256466&248146&959473\\
13 &4 &8 &2061236&1923200&5752584\\
17 &5 &11&17892658&16861298&46417126\\
19 &8 &10&154293738&146831730&317339530\\
23 &11&11&1386610844&1323991244&2166743586\\
29 &15&13&13568329736&13355969096&14811697522\\
31 &16&14&211902716210&207064883930&298881378\\
\bottomrule
\end{tabular}
\end{center}

\section{A sieve with trimming}\label{sec:trim}
To allow arbitrarily large prime powers, we will first work at fixed
heights. The previous sieve keeps extending even those prefixes already
hit. Here, after each step, retain exactly the guaranteed number of
\emph{unhit} prefixes. The price is that we must update our bound on
future excesses when we shrink the set.

\subsection{The recurrence}
For a period $A$ let $X$ consist of $G$ unhit residues. A test on $X$
chooses a residue for every divisor of $A$, \emph{including one}, and
counts at each point the number of choices it meets. Write $F$ for the
sum of $m\ge1$ such tests, with arbitrary choices, allowing repetitions.
Maintain a bound $H(m,z)$ on $\sum_{x\in X}(F(x)-z)_+$ for every such
$F$ and integer $z\ge0$.

For a new prime power $p^d$ coprime to $A$, put $a=(p^d-1)/(p-1)$,
$v'=p^d-(t+1)a$ and $k(y)=1+\sum_{s=1}^d\ind_{\{y\le p^{d-s}\}}$.
With $t,c$ nonnegative integers and $v'\ge0$, use the update
\begin{align}
 G'&=v'G-aH(1,t+1),\label{eq:trim-g}\\
 H'(m,z)&=G'(mc-z)_+ + \sum_{y=1}^{v'}H\bigl(mk(y),\max(z,mc)\bigr).
 \label{eq:trim-h}
\end{align}
We only use steps with $G'>0$. To justify \eqref{eq:trim-g}, use
\eqref{eq:excess}: for each new depth, the mixed conditions on the
prefix form one test minus its constant term, explaining the shift by
one. Before trimming, reverse compression of the last coordinate turns
$m$ tests at index $y$ into $mk(y)$ tests on $X$, one per compatible
depth and copy. This bounds the excess on the full retained set at any
threshold. Choose any $G'$ unhit points from it. On these points use
$(F-z)_+\le(F-\max(z,mc))_++(mc-z)_+$ and sum the first term over
the full set. This proves \eqref{eq:trim-h}. The sum over $y$ uses just
the consecutive differences of $v',\min(v',p^{d-1}),\ldots,1,0$ for
the positive widths used below.

\subsection{Two initial cases}
Start at $3^{12}5^8$ with the construction of Section~3. Thus
\[
 (u,v,R,L,W,b,w_1)=(265721,292969,177147,59049,78125,97656,214844).
\]
Call the case $2r\ge u$ heavy and the other case light. Put $w=w_1$.
Define $D_{s,j}=3^{12-s}w_j$ for $0\le s\le12$, except that
$D_{0,j}=uw_j$ for $j>1$. The following function bounds the excess
before trimming:
\begin{equation}\label{eq:envelope}
 E(m,z)=\sum_{j=1}^9\sum_{s=0}^{12}D_{s,j}
 \left[\pos{(s+1)jm-z}-\pos{sjm-z}\right].
\end{equation}
Indeed, compress the quinary fibres in the variational formula.
In layer $j$ there are $jm$ terms per ternary depth, now including
the unrestricted term. Each term meets at most $D_{s,j}$ points by
Lemma~\ref{lem:cap}. Charge the first $z$ terms in depth order, or all
terms if fewer, to the penalty on the test subset. The remaining terms
give exactly the displayed bound. In particular $E(1,2)=70927701783$.

\begin{lemma}\label{lem:start}
One may retain $G$ unhit points and use $H(1,2)\le B_0$ with
\[
\begin{array}{c|rr}
 &G&B_0\\\hline
 \text{heavy}&51898535156&64873168946\\
 \text{light}&56050417968&70997196094
\end{array}
\]
For these points a valid initial function is
\[
 H(m,z)=\begin{cases}m B_0+(2m-z)G,&z\le2m,\\ E(m,z),&z>2m.\end{cases}
\]
\end{lemma}
\begin{proof}
In \eqref{eq:initial} the depth-one cost $rI+(u-r)(b-I)$ is at most
$Rb$; in the light case it is at most $ub/2$ since $I\ge W>b/2$.
Substitution gives the stated lower bounds. The light excess follows
from \eqref{eq:envelope}. For the heavy excess, fix a single test and
consider the branch of its class of modulus $3$. Its branch is shared
across layers, and can be chosen arbitrarily if the class is absent on
the retained rows.

If it is left, consider layer one and subset sizes $x,y$ on the left
and right. The constant term and depth one together contribute at most
$(x+y)+x$ against a penalty $2(x+y)$. The next two terms together meet
at most $C^L_{2,1}+C^L_{3,1}+y$ points, counting multiplicities.
Indeed, this is immediate if at most one term is on the right; if both
are on the right, charge depth two to $y$ and use
$C^R_{3,1}\le (L/3)w\le L(w-b)\le C^L_{2,1}$, since $r\ge2L$.
Thus the contribution at depths two and three, after paying the
penalty, is at most $(L+L/3)(w-W)$ instead of $(L+L/3)w$.

If the shared class is right, in each layer $j>1$ the two paid terms
can be taken at depth zero. The $j$ depth-one terms then meet at most
$[(j-1)r+(u-r)]w_j$ points, rather than $jRw_j$. The saving summed
over these layers is
\[
 (R-r)\sum_{j>1}jw_j+(2r-u)W\ \ge\ (2R-u)W,
\]
since $\sum_{j>1}jw_j=175781\ge2W$. Subtract the smaller of the two
savings from $E(1,2)$ to obtain the heavy bound. Passing to a subset
cannot increase excess. Finally $(\sum_i F_i-2m)_+\le\sum_i(F_i-2)_+$
for the individual tests $F_i$, which gives the asserted function.
\end{proof}

\subsection{An ordered tail of arbitrary size}
\begin{proof}[Proof of Theorem~\ref{thm:tail}]
Apply \eqref{eq:trim-g}--\eqref{eq:trim-h} to both initial cases, using
the following tuples $(p,d,t,c)$ in order:
\[
 (7,7,1,2),\quad(11,5,3,4),\quad(13,5,3,4),\quad(17,4,7,8),\quad(19,4,7,16).
\]
Let $C=3^{12}5^8 7^7 11^5 13^5 17^4 19^4$. In both cases the resulting
integers satisfy
\begin{equation}\label{eq:pay}
 40000\bigl(27G-H(1,1)\bigr)>28C.
\end{equation}
This finite calculation and all numerical inequalities below are
reproducible with \texttt{blocks.py}, using the displayed recurrences.

The factor $q$ is coprime to $C$. Put $a=q(\mass(q)-1)\le q/28$.
At period $Cq$, classes having moduli $b>1$ dividing $q$ alone remove
at most $a$ positions per retained point. For each such $b$, the classes
of moduli $db$ with $1<d\mid C$ have at most $H(1,1)$ incidences on
the retained prefixes: this is one test less the constant term. Each
incidence costs at most $q/b$ positions. Hence the uncovered count is
at least $G(q-a)-aH(1,1)>Cq/40000$ by \eqref{eq:pay}.

Increase the exponents of $C$ as necessary to dominate the first seven
exponents of $Q$, padding missing entries with zero. Call the result
$C'$. Restrict any completed assignment on $C'q$ to divisors of $Cq$.
The old missed fraction lifts unchanged, and the new classes can cost
at most the sum of their densities. This loss is bounded by
\[
 \mass(q)\bigl(\mass(C')-\mass(C)\bigr)
 \le\frac{29}{28}\left(\prod_{\substack{p\mid C\\p\,\mathrm{prime}}}
 \frac{p}{p-1}-\mass(C)\right)<\frac1{40000}-\frac1{70000}.
\]
Lemma~\ref{lem:transfer}, replacing only the first seven primes and
leaving the suffix unchanged, gives the result on $Q$.
\end{proof}

\begin{corollary}[Nine prime factors]\label{cor:nine}
If $\rk(Q)=9$ and $P_8\ge59$, then $\rho(\F)>1/70000$.
\end{corollary}
\begin{proof}
Here $q=P_8^{e_8}P_9^{e_9}$. Bounding the two geometric sums by their
infinite sums gives
\[
 \mass(q)-1\le \left(\frac{59}{58}\right)^2-1
 =\frac{117}{3364}<\frac1{28}.
\]
Apply Theorem~\ref{thm:tail}.
\end{proof}

\subsection{A single eight-prime period}
For $k\ge1$ put $B_k=\prod_{i=1}^k p_i^{\lfloor(p_{k+1}-1)/p_i\rfloor}$.
\begin{lemma}\label{lem:eight}
The integer $B_8=22435507995972946875$ is not coverable.
\end{lemma}
\begin{proof}
From Lemma~\ref{lem:start} take the first three steps of the preceding
calculation, then $(17,1,7,8),(19,1,7,12),(23,1,0,0)$. The resulting
period is $3^{12}5^8 7^7 11^5 13^5\cdot17\cdot19\cdot23$.
The recurrence gives respectively $1764856661765421443162627622$ and
$8811250321278913577589644446$ surviving points as lower bounds.
The exponent vector of $B_8$ is $(9,5,4,2,2,1,1,1)$, so $B_8$ divides
this period. A cover would extend by completion, a contradiction.
\end{proof}

\section{Replacing a top digit}\label{sec:spread}
\begin{lemma}\label{lem:exchange}
Let $M$ be odd and positive, and $p<D$ distinct odd primes not dividing
$M$. If $Mp^{f+1}$ is coverable and $\lfloor(D-1)/p\rfloor\le f$,
then $MDp^f$ is coverable.
\end{lemma}
\begin{proof}
Keep all classes of moduli dividing $Mp^f$. For each $a\mid M$ let
$z$ be the old residue at $ap^{f+1}$ and put
$b=\lfloor z/p^f\rfloor\bmod p$, using a nonnegative representative.
For every $0\le j\le\lfloor(D-1)/p\rfloor$ with $b+pj<D$, take the class
\[
 x\equiv z\pmod{ap^j},\qquad x\equiv b+pj\pmod D.
\]
The combined modulus $Dap^j$ divides $MDp^f$; the new moduli are
distinct because $p\nmid a$, and none of the retained moduli contains $D$.

For any $x$ let $y=x\bmod D$ and choose $x'$ with $x'\equiv x\pmod M$
and $x'\equiv (x\bmod p^f)+p^fy\pmod{p^{f+1}}$. If $x'$ is covered
by a retained class then so is $x$. Otherwise a class at $ap^{f+1}$
covers $x'$. Its digit $b$ equals $y\bmod p$, and $x\equiv z\pmod{ap^f}$.
Thus $j=\lfloor y/p\rfloor\le f$ gives one of the new classes covering
$x$. Complete any unused moduli arbitrarily.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weight}]
By digit pullback and completion as in Lemma~\ref{lem:transfer}, $Q_*$
is coverable. At rank $k$ put $D=p_{k+1}$. If some exponent $f+1$ at
$p=p_i$ exceeds $\lfloor(D-1)/p\rfloor$, apply Lemma~\ref{lem:exchange}.
Since the cap is at least one, $f\ge1$. The step adds the prime $D$,
loses no prime, and preserves the total weight. The nonnegative integer
$\wt(Q)-k$ decreases by one, so the process stops. At termination the
period divides $B_K$. If $K\le8$, then $B_K\mid B_8$, contrary to
Lemma~\ref{lem:eight} and completion. This proves all the assertions.
\end{proof}

\begin{samepage}
\begin{corollary}[Fixed weight]\label{cor:fixed}
For every integer $m\ge0$, a cover with $\wt(Q)=m$ exists if and only if
at least one of the following finitely many periods is coverable:
\[
 N=\prod_{i=1}^K p_i^{b_i},\qquad 9\le K\le m,\qquad
 \sum_{i=1}^K b_i=m,\qquad
 1\le b_i\le\left\lfloor\frac{p_{K+1}-1}{p_i}\right\rfloor .
\]
\end{corollary}
\begin{proof}
The forward implication is Theorem~\ref{thm:weight}. Conversely, take
all the nonunit divisors of a coverable candidate as moduli. They include
$N$ itself and all divide $N$, so their least common multiple is exactly
$N$. Periodicity gives a cover of $\Z$, and unique factorization gives
$\wt(N)=\sum_i b_i=m$. The list is empty for $m<9$.
\end{proof}
\end{samepage}

Without fixing $m$, nonexistence is equivalent to noncoverability of
every $B_K$ for $K\ge9$. The latter equivalence alone also follows by
compression and the fact that every fixed compressed period divides
all sufficiently late $B_K$. The point of the exchange is the weight
constraint \emph{before} completing to $B_K$. Prime compression alone
already gives finitely many exponent compositions at fixed weight;
the exchange imposes the coordinate caps as well. A single exchange
increases the period by a factor $D/p$. The argument does not exclude
every eight-prime period.

\section{Verification and provenance}\label{sec:lean}
The companion Lean~4.36.0 development proves the three theorems, both
corollaries and the unbounded equivalence.
In \texttt{Solution.lean}, under \texttt{OddCover},
the declarations are as follows. Prime indices in Lean start at zero.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Declaration\\
\midrule
Theorem~\ref{thm:main} & \texttt{compressed\_density}, \texttt{period\_bound}\\
Theorem~\ref{thm:tail} & \texttt{tail\_density}, \texttt{tail\_mass}\\
Corollary~\ref{cor:nine} & \texttt{nine\_density}\\
Theorem~\ref{thm:weight} & \texttt{weight\_preserving}\\
Corollary~\ref{cor:fixed} & \texttt{fixed\_weight}\\
Equivalence for $B_K$, $K\ge9$ & \texttt{standard\_periods}\\
\bottomrule
\end{tabular}
\end{center}
The theorem \texttt{OddSieve.odd\_covering\_compressed\_bound} also gives
the joint conclusion $Q\ge Q_*>\bound$. The proof library
adapts parts of the Centurion development of Mian and Siddique~\cite{ms}.
The package records the upstream revision and modifications.

The Lean proof does not import Python output. For the finite-period
theorem the formal scan allows 24 exceptions; three pass ordinary
retests with different parameters. A linear upper bound on the excess,
tested at corners of the budget ranges, deals with 16 more. For the five
remaining periods, a discount from the shared first anchor handles the
triples still pending. These steps are in \texttt{SieveRetest},
\texttt{SieveFive}, \texttt{SieveFirst} and \texttt{SieveBound}.
The 105 refinements and the minimum in \eqref{eq:minimum} describe
the Python calculation, not a formal execution trace. For the ordered
tail and exchange see \texttt{SieveSevenTail}, \texttt{SieveOrdered},
\texttt{SieveExchange}, \texttt{SieveSpread} and \texttt{SieveEight}.

The eight declarations can be checked against a separate Mathlib-only
specification with \texttt{checks/Match.lean}. The local axiom audit
of the proof modules found only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound} as theorem dependencies. This checks the Lean
statements, not the fidelity of every sentence or numerical illustration
in this manuscript.

\paragraph{Research disclosure.}
OpenAI Codex (AI) did most of the mathematical development, proof writing,
Lean formalization, computation and drafting. The work has not yet been
reviewed by a human. The two finite scans check arithmetic, not their
shared reduction. No external certification is claimed.
This manuscript is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}